\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=2.6cm]{geometry}
\usepackage[hidelinks]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{thmA}{Theorem A}
\newtheorem*{thmC}{Theorem C}
\newtheorem*{mainthm}{Main Theorem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\cork}{\operatorname{corank}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\Img}{\operatorname{im}}
\newcommand{\AND}{\mathbin{\&}}
\newcommand{\sub}{\subseteq}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\old}{\mathrm{old}}
\newcommand{\new}{\mathrm{new}}

\title{Old and new Drinfeld cusp forms of level $t$ in characteristic $2$:\\ the weights $k=2^m+1$}
\author{David Niedbala Giraudin\\[2pt]
\small Independent researcher, France\quad ORCID 0009-0009-1526-1178}
\date{18 November 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $q=2$, $A=\F_2[t]$, and let $U_t$ be the Atkin operator on the space $S_k(\Gamma_0(t))$ of
Drinfeld cusp forms of level $t$. For every weight $k=2^m+1$ we prove that $S_k(\Gamma_0(t))$ is
the direct sum of its oldforms and its newforms, that $k/2$ is the largest slope of $U_t$, and that
no oldform has slope $k/2$. This is Conjecture~1.2(3) of Bandini and Valentino, and their
conjectured old/new decomposition, for this infinite family of weights in characteristic $2$, where
the known methods do not apply. We also obtain the characteristic polynomial of $U_t$ in closed
form in terms of that of the Hecke operator $T_t$ in level one, and the bound: every slope of $T_t$
on $S_k(\GL_2(A))$ is at most $J_m=(2^m-(-1)^m)/3$. The proof rests on a combinatorial theorem: the
leading principal minors of the Bandini--Valentino matrix are nonzero exactly at the Jacobsthal
numbers; equivalently, the number of perfect matchings of the graph of nonempty subsets of
$\{1,\dots,m\}$ joined when disjoint or nested is odd exactly when the number of vertices plus one
is a Jacobsthal number.
\end{abstract}

\paragraph{Status.} Statements labelled \textsc{proved} carry a complete proof in this text.
Statements labelled \textsc{verified} have been checked by computer only, over the range indicated;
statements labelled \textsc{open} are neither. Every computational assertion is reproduced by the
ancillary script \texttt{anc/verif\_all.py} (pure Python with numpy, 52 checks, about one minute).
The text has not been read by any person other than the author. Prepared with Claude (Anthropic),
which carried out the computations and drafted the proofs under the author's direction. The author
is responsible for the content.

\section{Introduction}

\subsection{Setting}
Let $q$ be a power of a prime $p$ and $A=\F_q[t]$. Bandini and Valentino~\cite{BV18,BV19} gave an
explicit formula for the Atkin operator $U_t$ on Drinfeld cusp forms of level $\Gamma_0(t)$, and
in~\cite{BV22a} they extracted from it a matrix $M$ over $\F_q$ such that, on the block of
dimension $n$,
\[
U_t=MD,\qquad D=\mathrm{diag}(t^{s_1},\dots,t^{s_n}),\qquad s_i=j+1+(i-1)(q-1),\quad
k=2j+2+(n-1)(q-1)
\]
\cite[(11), (12)]{BV22a}. For $q=2$ one has $j=0$, hence $s_i=i$ and $k=n+1$: the whole space
$S_k(\Gamma_0(t))$ has dimension $n=k-1$. Throughout,
\[
q=2,\qquad n=2^m,\qquad k=2^m+1\qquad(m\ge1).
\]
We write $J_r=(2^r-(-1)^r)/3$ for the Jacobsthal numbers $0,1,1,3,5,11,21,43,85,171,\dots$; they
satisfy
\begin{equation}\label{eq:jac}
J_r+J_{r+1}=2^r,\qquad J_{r+1}=J_r+2J_{r-1}.
\end{equation}

\subsection{Known results}
\begin{itemize}
\item[(K1)] Every newform of level $t$ has slope $k/2$ \cite[Section~2.6.2]{BV22a}: the Fricke
involution gives $U_t^2=t^k$ on the space of newforms.
\item[(K2)] Bandini and Valentino conjectured that $S_k(\Gamma_0(t))$ is the direct sum of
oldforms and newforms \cite[Conj.~2.6(3)]{BV22a}, and that $k/2$ is the maximal slope, with no
oldform of slope $k/2$ \cite[Conj.~1.2(3)]{BV23b}. These are equivalent \cite[Thm.~3.15]{Val22};
and \cite[Thm.~5.1, Rem.~5.3]{BV22a} reduces them to the absence of an eigenvalue $t^{k/2}$ (up to
sign) for the Hecke operator $T_t$ in level one. Their own slope bound \cite[Thm.~6.4]{BV22a} is of
order $n^2$.
\item[(K3)] The decomposition is known when $\dim S_k(\GL_2(A))=1$ \cite{BV23a}, when it is at
most~$2$ \cite{DK23}, when every Hecke eigenvalue in level one has multiplicity less than $p$
\cite{dV26}, and, for $q$ \emph{odd}, when $\dim S_k(\Gamma_0(t))$ is even \cite{Dal26}. For $q=2$
and $k=2^m+1$ with $m\ge3$ none of these applies: $\dim S_k(\GL_2(A))=J_m\ge3$, the characteristic
is even, and the level-one eigenvalues are multiple roots (Remark~\ref{rem:dv}). In characteristic
$2$ the trace method of \cite{dV26} determines the eigenvalues of odd multiplicity and gives no
information on those of even multiplicity. The recent strong Ramanujan bound of de
Vries~\cite{dV26b} is a bound on traces; as stated there, it does not imply the corresponding bound
for repeated Hecke eigenvalues in characteristic~$2$.
\item[(K4)] For $q=2$ the slopes have been computed and tabulated:
\cite[Ex.~6.10]{BV22a} for $k=9$, $17$, $33$, $65$, $129$ and \cite[Section~4]{Hat21} for $k\le23$. The elementary lower
bound~\eqref{eq:elem} below is \cite[Lem.~2.3(3)]{Hat21}.
\end{itemize}

\subsection{Results}

\begin{thmA}[\textsc{proved}]
Let $S$ be the symmetric matrix over $\F_2$, indexed by the integers $p,q\ge0$ written in binary,
with
\[
S_{pq}=[p\AND q=0]+[p\sub q]+[q\sub p]\pmod 2 .
\]
Then $\det S[0{:}i]$ is nonzero if and only if $i$ is a Jacobsthal number, and
$\cork S[0{:}i]$ is the distance from $i$ to the set $\{J_r\}$. Equivalently: let $L_N$ be the
graph whose vertices are the integers $1,\dots,N$, viewed as nonempty finite sets of positive
integers through their binary digits, two of them being adjacent when the sets are disjoint or
nested. Then $L_N$ has an \emph{odd} number of perfect matchings if and only if $N+1$ is a
Jacobsthal number.
\end{thmA}

\begin{thmC}[\textsc{proved}]
For $k=2^m+1$, every slope of the Hecke operator $T_t$ on $S_k(\GL_2(A))$ is at most $J_m$. More
precisely $\dim S_k(\GL_2(A))=J_m$, and $v_t(\det T_t)=J_m(J_m+1)/2$.
\end{thmC}

\begin{mainthm}[\textsc{proved}]
For $q=2$ and $k=2^m+1$:
\begin{itemize}
\item[(i)] $S_k(\Gamma_0(t))=S_k^{\old}(\Gamma_0(t))\oplus S_k^{\new}(\Gamma_0(t))$, with
$\dim S^{\old}=2J_m$ and $\dim S^{\new}=2J_{m-1}$;
\item[(ii)] the characteristic polynomial of $U_t$ is
$X^{J_m}\cdot P_m(X)\cdot(X^2+t^k)^{J_{m-1}}$, where $P_m$ is the characteristic polynomial of
$T_t$ on $S_k(\GL_2(A))$;
\item[(iii)] $k/2$ is the largest slope of $U_t$, it occurs with multiplicity exactly $2J_{m-1}$,
carried by the newforms, and every nonzero slope of an oldform is at most $J_m<k/2$.
\end{itemize}
In particular Conjecture~1.2(3) of \cite{BV23b}, and the decomposition conjecture
\cite[Conj.~2.6(3)]{BV22a}, hold for these weights.
\end{mainthm}

We recall that the decomposition fails in general at levels which are not powers of a prime
\cite{DK23}, \cite[Section~4]{BV23b}; the level $t$ considered here is prime.

\subsection{What is new}
To our knowledge, after a literature search in November 2026, Theorem~A, Theorem~C and the Main
Theorem are new. We claim nothing on the numerical pattern of the slopes, which is in
\cite[Ex.~6.10]{BV22a} and \cite{Hat21}; on the slope of newforms, which is (K1); or on the lower
bound~\eqref{eq:elem}, which is Hattori's. Remark~\ref{rem:tower} records, as \textsc{verified}
only, the finer statement that the slopes of $T_t$ in weight $2^m+1$ are exactly the slopes of
$U_t$ in weight $2^{m-1}+1$, in line with \cite[Conj.~6.9]{BV22a}.

\section{The matrix and its group-algebra structure}

\subsection{The matrix}
Specialising \cite[(11)]{BV22a} at $q=2$ (so $j=0$) and reducing modulo $2$, the matrix $M$ has
entries, for $1\le a,b\le n$,
\[
m_{a,b}=\binom{n-a}{n-b}+\binom{n-a}{b-1}\ (a\ne b),\qquad m_{a,a}=\binom{n-a}{a-1}.
\]
Index rows and columns by $p=a-1$ and $q=b-1$ in $[0,2^m)$, written in binary, and put
\[
U_{pq}=[p\sub q],\qquad V=U^{\mathsf T},\qquad T_{pq}=[p\AND q=0],\qquad
\Pi_{pq}=[q=2^m-1-p],
\]
where $2^m-1-p$ is the complement of $p$ in $m$ bits, and $I$ is the identity.

\begin{proposition}[\textsc{proved}]\label{prop:M}
$M=I+T+U$, and $D=\mathrm{diag}(t^{q+1})$.
\end{proposition}
\begin{proof}
By Lucas' theorem $\binom{x}{y}$ is odd iff $y\sub x$. With $x=n-a=\bar p$ (the complement of $p$ in
$m$ bits, since $n-1-p=\bar p$) the condition $n-b\sub\bar p$ reads $\bar q\sub\bar p$, i.e.
$p\sub q$; and $b-1\sub\bar p$ reads $p\AND q=0$. The diagonal is $\binom{\bar p}{p}=[p\AND p=0]
=[p=0]$, which is the diagonal of $I+T+U$. The off-diagonal entries are those of $T+U$.
\end{proof}
[Checked entry by entry against \cite[(11)]{BV22a} for $m\le6$.]

\subsection{Tensor structure}
Put $u=\begin{pmatrix}1&1\\0&1\end{pmatrix}$, $v=\begin{pmatrix}1&0\\1&1\end{pmatrix}$,
$\pi=\begin{pmatrix}0&1\\1&0\end{pmatrix}$, $t_0=\begin{pmatrix}1&1\\1&0\end{pmatrix}$ in
$\GL_2(\F_2)$. Since the conditions defining $U,V,T,\Pi$ are bitwise,
\[
U=u^{\otimes m},\quad V=v^{\otimes m},\quad \Pi=\pi^{\otimes m},\quad T=t_0^{\otimes m},
\]
and the relations $u^2=v^2=\pi^2=1$, $t_0=u\pi=vu$, $\pi u\pi=v$, $t_0^3=1$, checked on $2\times2$
matrices, give
\begin{equation}\label{eq:rel}
U^2=V^2=\Pi^2=I,\quad T=U\Pi=VU,\quad \Pi U\Pi=V,\quad T^3=I,\quad \Pi U=T^{-1}=T^2,\quad
\Pi=UVU.
\end{equation}
Thus $G=\langle U,\Pi\rangle$ is a quotient of $\GL_2(\F_2)=S_3$, acting on $\F_2^{2^m}$ as the
$m$-th tensor power of the natural module $N=\F_2^2$. The matrix $M$ is the image of $z=1+t_0+u$ in
$\F_2[S_3]$.

\subsection{Identities (\textsc{proved})}
In $\F_2[S_3]$ one checks directly $z^3=z$ and $z^2=\pi z$. Hence
\begin{equation}\label{eq:M3}
M^3=M,\qquad M^2=\Pi M.
\end{equation}
Moreover $S:=T+U+V$ is symmetric ($T$ is, and $V=U^{\mathsf T}$), and
\begin{equation}\label{eq:MVS}
M=VS
\end{equation}
since $V(T+U+V)=U+T+I$ by~\eqref{eq:rel}. $V$ is lower unitriangular in the numerical order,
because $q\sub p$ implies $q\le p$. Finally the row and the column of index $0$ of $S$ are $e_0$
($S_{0q}=1+[q=0]+1$), and $S_{pp}=0$ for $p\ge1$. Hence, for every $i\ge1$,
\[
S[0{:}i]=(1)\oplus S[1{:}i],\qquad\text{with $S[1{:}i]$ symmetric with zero diagonal,}
\]
i.e.\ alternating; so $\rk S[0{:}i]$ is \emph{odd}, and since adding one row and one column changes
the rank by at most $2$,
\begin{equation}\label{eq:step}
\cork S[0{:}i]\ \text{changes by exactly $+1$ or $-1$ at each step $i\to i+1$ with $i\ge1$.}
\end{equation}

\section{Theorem A}

Write $S_m,U_m,\dots$ for the matrices of size $2^m$, $W_i=\mathrm{span}(e_0,\dots,e_{i-1})$, and
note that $S_m$ is the leading block of $S_{m+1}$, so that $\det S[0{:}i]$ does not depend on $m$
once $2^m\ge i$. Splitting the indices of size $2^{m+1}$ by the leading bit, the bitwise
definitions give
\begin{equation}\label{eq:blocks}
S_{m+1}=\begin{pmatrix}S&T+U\\T+V&U+V\end{pmatrix},\qquad
V_{m+1}=\begin{pmatrix}V&0\\V&V\end{pmatrix},\qquad
\Pi_{m+1}=\begin{pmatrix}0&\Pi\\\Pi&0\end{pmatrix},
\end{equation}
with $S,T,U,V,\Pi$ at level $m$.

\begin{lemma}[\textsc{proved}]\label{lem:ker}
Let $m\ge1$ and $X:=\Pi(I+U)(I+\Pi)=I+V+T^2+\Pi$. Then $(y,z)$ lies in $\ker S_{m+1}$ if and only if
\[
y=(\Pi+T^2)z\qquad\text{and}\qquad Xz=0.
\]
Consequently $\rk S_{m+1}=2^m+\rk X$.
\end{lemma}
\begin{proof}
The equality of the two expressions of $X$ follows from~\eqref{eq:rel}. The equations are
$Sy+(T+U)z=0$ and $(T+V)y+(U+V)z=0$. Multiplying the second by $V$ and using $VT=U$, $VU=T$ gives
$(U+I)y+(T+I)z=0$. Adding $(U+T)$ times this to the first equation, and using
$(U+T)(U+I)=I+U+V+T$ and $(U+T)(T+I)=\Pi+T^2+T+U$, one gets $y=(\Pi+T^2)z$. Substituting,
$(U+I)(\Pi+T^2)+(T+I)=T+V+\Pi+T^2+T+I=X$. These operations are invertible, so $z\mapsto(y,z)$ is a
bijection $\ker X\to\ker S_{m+1}$, and $\cork S_{m+1}=\cork X$.
\end{proof}

\begin{proposition}[dyadic case, \textsc{proved}]\label{prop:dyadic}
$\rk S_m=J_{m+1}$ and $\cork S_m=J_m$ for all $m\ge0$.
\end{proposition}
\begin{proof}
For $m=0,1$ this is direct ($S_1=\mathrm{diag}(1,0)$). Let $m\ge1$. Since $\Pi$ is a fixed-point-free
involution, $I+\Pi$ has image $\Fix(\Pi)$, of dimension $2^{m-1}$, hence
\[
\rk X=\rk(I+U)(I+\Pi)=2^{m-1}-\dim\bigl(\Fix(\Pi)\cap\Fix(U)\bigr)=2^{m-1}-\dim\Fix(G).
\]
Now $\F_2^{2^m}=N^{\otimes m}$ as a $G$-module. The restriction of $N$ to $\langle u\rangle$ is the
regular module, so $N^{\otimes m}$ is free over the Sylow $2$-subgroup $\langle U\rangle$, hence
projective over $\F_2[S_3]$ (Higman's criterion~\cite{Hig54}). The projective indecomposables are
$N$ (simple, on which $t_0$ acts without fixed vector) and the projective cover $P$ of the trivial
module (dimension $2$, on which $t_0$ acts trivially); thus $N^{\otimes m}=P^{a_m}\oplus N^{b_m}$,
$\dim\Fix(t_0)=2a_m$ and $\dim\Fix(G)=a_m$. Over $\F_4$ the element $t_0$ acts on $N$ with
eigenvalues $\omega,\omega^2$ ($\omega^2+\omega+1=0$), so it has a $2$-dimensional fixed space on
$N\otimes N$ and none on $P\otimes N$; as these modules are projective, $N\otimes N=P\oplus N$ and
$P\otimes N=N\oplus N$. Hence $a_{m+1}=b_m$, $b_{m+1}=2a_m+b_m$, $a_1=0$, $b_1=1$, which
by~\eqref{eq:jac} gives $a_m=J_{m-1}$, $b_m=J_m$. By Lemma~\ref{lem:ker},
$\rk S_{m+1}=2^m+2^{m-1}-J_{m-1}=2^m+J_m=J_{m+2}$.
\end{proof}
(Independently, $\dim\Fix(T)=(2^m+2(-1)^m)/3=2J_{m-1}$ is the multiplicity computed by Bacher and
Chapman for the symmetric Pascal matrix~\cite{BC04}.)

\begin{theorem}[\textsc{proved}]\label{thm:inj}
$\ker S_m\cap W_{J_{m+1}}=0$ for every $m\ge0$.
\end{theorem}
\begin{proof}
Induction in steps of two; $m=0,1$ are immediate. Let $m\ge2$ and suppose $v\ne0$ lies in
$\ker S_m\cap W_{J_{m+1}}$. Split $v=(y,z)$ along the leading bit (level $m-1$). As
$J_{m+1}-2^{m-1}=J_{m-1}$ by~\eqref{eq:jac}, $z$ is supported in $[0,J_{m-1})$. By
Lemma~\ref{lem:ker} at level $m-1$, $y=(\Pi+T^2)z$, so $z\ne0$, and $Xz=0$, i.e.\ $c:=(I+\Pi)z$ lies
in $\Fix(U)\cap\Fix(\Pi)$. The support of $\Pi z$ is contained in
$[2^{m-1}-J_{m-1},2^{m-1})=[J_m,2^{m-1})$, disjoint from that of $z$, so $c\ne0$, and $c$ vanishes
on $[J_{m-1},J_m)$.

Now split $c=(a,b)$ along the leading bit of level $m-1$, with level $m-2$ blocks marked by a
prime. By~\eqref{eq:blocks}, $\Pi c=c$ gives $b=\Pi'a$, and $Vc=c$ (which holds since $Uc=c$ and
$V=\Pi U\Pi$) gives $V'a=a$ and $(V'+I)b=a$. As $\Pi'U'\Pi'=V'$, one has $(V'+I)\Pi'=\Pi'(U'+I)$, so
$a=\Pi'(U'+I)a$, i.e.\ $\Pi'a=(U'+I)a$, and then
\[
a=(V'+I)\Pi'a=(V'+I)(U'+I)a=(S'+I)a,
\]
so $S'a=0$. Since $J_{m-1}\le2^{m-2}\le J_m$, the vector $a$ is supported in $[0,J_{m-1})$, and
$a\ne0$ because $b=\Pi'a$ and $c\ne0$. Thus $a$ is a nonzero element of
$\ker S_{m-2}\cap W_{J_{m-1}}$, contradicting the induction.
\end{proof}

\begin{corollary}[\textsc{proved}]\label{cor:A}
$\det S[0{:}J_r]\ne0$ for every $r$, and $\cork S[0{:}i]=\mathrm{dist}(i,\{J_r\})$ for every $i\ge1$.
\end{corollary}
\begin{proof}
$S_m$ is symmetric with radical $\ker S_m$ of dimension $J_m$ (Proposition~\ref{prop:dyadic}). By
Theorem~\ref{thm:inj} and $J_m+J_{m+1}=2^m$, $\F_2^{2^m}=W_{J_{m+1}}\oplus\ker S_m$, so the form
restricted to $W_{J_{m+1}}$ is nondegenerate: $\det S[0{:}J_{m+1}]\ne0$. For $r\ge2$ one has
$J_r\le2^{r-1}\le J_{r+1}$ with $2^{r-1}-J_r=J_{r+1}-2^{r-1}=J_{r-1}$, and
$\cork S[0{:}2^{r-1}]=J_{r-1}$. By~\eqref{eq:step} the corank moves by $\pm1$ at each step, so on
$[J_r,2^{r-1}]$ it must rise by $1$ at every step and on $[2^{r-1},J_{r+1}]$ fall by $1$ at every
step.
\end{proof}

\begin{remark}[the combinatorial form, \textsc{proved}]
For $p,q$ nonzero and distinct, ``$p\AND q=0$'' and ``$p\sub q$'' exclude each other, so
$S_{pq}=1$ exactly when the sets $p,q$ are disjoint or nested: $S[1{:}i]$ is the adjacency matrix
of $L_{i-1}$. By~\eqref{eq:step}, $\det S[0{:}i]=\det S[1{:}i]$, the determinant of an alternating
matrix, which over $\F_2$ equals its Pfaffian, i.e.\ the number of perfect matchings of $L_{i-1}$
modulo $2$. Corollary~\ref{cor:A} is therefore the matching statement of Theorem~A. [Matchings
counted directly for $N\le16$.]
\end{remark}

\section{Level one}

Let $W_0=\ker(M^{\mathsf T})$, the left kernel of $M$. By~\eqref{eq:MVS} and
Proposition~\ref{prop:dyadic}, $\rk M=\rk S=J_{m+1}$ and $\dim W_0=J_m$. Put
\[
f(i)=\dim(W_0\cap W_i),\qquad g(i)=\dim\bigl(W_0\cap\mathrm{span}(e_i,\dots,e_{n-1})\bigr).
\]

\begin{lemma}[\textsc{proved}]\label{lem:pi}
$\Pi W_0=W_0$.
\end{lemma}
\begin{proof}
$x$ is in $\Pi W_0$ iff $M^{\mathsf T}\Pi x=0$. By~\eqref{eq:M3},
$M^{\mathsf T}\Pi=(\Pi M)^{\mathsf T}=(M^{\mathsf T})^2$, and $\ker(M^{\mathsf T})^2=\ker M^{\mathsf T}$
because $(M^{\mathsf T})^3=M^{\mathsf T}$.
\end{proof}

\begin{lemma}[\textsc{proved}]\label{lem:fg}
$f(i)=0$ for $i\le J_{m+1}$, and $g(i)=f(n-i)$ for all $i$. In particular $g(J_m)=f(J_{m+1})=0$.
\end{lemma}
\begin{proof}
$f(i)=i-\rk(\text{first $i$ rows of $M$})$, and the first $i$ rows of $M$ are $V[0{:}i,0{:}i]$ times
the first $i$ rows of $S$, $V$ being lower unitriangular; these are independent for $i\le J_{m+1}$
by Corollary~\ref{cor:A}. The identity $g(i)=f(n-i)$ follows from Lemma~\ref{lem:pi}, since $\Pi$
maps $\mathrm{span}(e_i,\dots,e_{n-1})$ onto $W_{n-i}$. Finally $n-J_m=J_{m+1}$.
\end{proof}

\begin{theorem}[\textsc{proved}]\label{thm:level1}
$\rk(M+\Pi)=J_m$ and $\det(M+\Pi)[0{:}J_m]\ne0$.
\end{theorem}
\begin{proof}
(a) $\ker(M+\Pi)=\Img(M)$. If $Mx=\Pi x$ then, by~\eqref{eq:M3}, $x=\Pi\Pi x=\Pi Mx=M^2x=M(\Pi x)$,
so $x$ is in $\Img(M)$; conversely $(M+\Pi)M=M^2+\Pi M=0$. Hence $\rk(M+\Pi)=2^m-J_{m+1}=J_m$.

(b) By~\eqref{eq:rel} and~\eqref{eq:MVS}, $M+\Pi=V(S+V\Pi)=V(S+T^2)$, and $S+T^2$ is symmetric
($T^2=UV$ is, as $T$ is symmetric). Since $V$ is invertible and lower unitriangular,
$\det(M+\Pi)[0{:}i]=\det(S+T^2)[0{:}i]$ for all $i$, and the radical of $S+T^2$ is
$\ker(S+T^2)=\ker(M+\Pi)=\Img(M)=W_0^{\perp}$.

(c) $W_{J_m}\cap W_0^{\perp}=0$. Indeed its orthogonal is $\mathrm{span}(e_{J_m},\dots,e_{n-1})+W_0$,
a sum of spaces of dimensions $J_{m+1}$ and $J_m$ whose intersection has dimension $g(J_m)=0$ by
Lemma~\ref{lem:fg}; it is therefore the whole space.

(d) Since $\dim W_{J_m}+\dim W_0^{\perp}=J_m+J_{m+1}=2^m$, (c) gives
$\F_2^{2^m}=W_{J_m}\oplus\mathrm{rad}(S+T^2)$, so the form $S+T^2$ is nondegenerate on $W_{J_m}$,
i.e.\ $\det(S+T^2)[0{:}J_m]\ne0$.
\end{proof}

\subsection{The Hecke operator in level one}
By \cite[(14), (15)]{BV22a}, the Fricke matrix is (up to a power of $t$) the antidiagonal matrix $F$
with $Fe_b=(-t)^{s_b}e_{n+1-b}$, the trace is $T_r=I+MA$ with $A$ antidiagonal of entries $\pm1$,
and $AF=D$. Modulo $2$, $A=\Pi$ and $F=\Pi D$, so
\[
T_rF=(I+M\Pi)\Pi D=(M+\Pi)D.
\]
(For odd $q$, Dalal \cite[Prop.~3.2]{Dal26} writes the trace matrix as $M+A$.) By
\cite[Rem.~5.3]{BV22a}, $T_rF$ maps $S_k(\Gamma_0(t))$ into the image of $\delta_1$, which is the
image of the idempotent $T_r$, and acts there as $T_t$. Hence
$\dim S_k(\GL_2(A))=\rk T_r=\rk(M+\Pi)=J_m$, and
\begin{equation}\label{eq:char1}
\mathrm{char}\bigl((M+\Pi)D\bigr)=X^{n-J_m}\cdot P_m(X),
\end{equation}
where $P_m$ is the characteristic polynomial of $T_t$ on $S_k(\GL_2(A))$.

\section{Slopes, and the Main Theorem}

\subsection{The elementary bound}
For any matrix $B$ over $\F_2$, the coefficient of $X^{n-j}$ in $\mathrm{char}(BD)$ is
$E_j=\sum_{|\sigma|=j}\det B[\sigma,\sigma]\cdot t^{\sum_{q\in\sigma}(q+1)}$, and the least exponent
occurring is reached only for $\sigma=\{0,\dots,j-1\}$; hence
\begin{equation}\label{eq:elem}
v_t(E_j)\ge j(j+1)/2,\qquad\text{with equality iff }\det B[0{:}j]\ne0
\end{equation}
(\cite[Lem.~2.3(3)]{Hat21} in the framework of glissando matrices).

\begin{proof}[Proof of Theorem~C]
Apply~\eqref{eq:elem} to $B=M+\Pi$. By~\eqref{eq:char1} the coefficients of $P_m$ are
$E_0,\dots,E_{J_m}$, and by Theorem~\ref{thm:level1} $v_t(E_{J_m})=J_m(J_m+1)/2$. The largest slope
of the Newton polygon of $P_m$ is the maximum over $j<J_m$ of
$(v(E_{J_m})-v(E_j))/(J_m-j)$, which by~\eqref{eq:elem} is at most
\[
\max_{j<J_m}\frac{J_m(J_m+1)-j(j+1)}{2(J_m-j)}=\max_{j<J_m}\frac{J_m+j+1}{2}=J_m.\qedhere
\]
\end{proof}

\begin{proof}[Proof of the Main Theorem]
(i) By \cite[Thm.~5.1]{BV22a} the decomposition holds iff $I-t^{-k}(T_rF)^2$ is invertible, i.e.\
iff no eigenvalue $\lambda$ of $T_rF$ satisfies $\lambda^2=t^k$. The eigenvalues of $T_rF$ are $0$
and those of $T_t$, whose valuations are at most $J_m$ by Theorem~C, while $\lambda^2=t^k$ forces
$v(\lambda)=k/2$; and $2J_m<2^m+1=k$. So the decomposition holds. The map $\delta$ is injective
\cite[Section~2.6.1]{BV22a}, so $\dim S^{\old}=2J_m$, and
$\dim S^{\new}=n-2J_m=J_{m+1}-J_m=2J_{m-1}$.

(ii) On $S^{\old}=\delta_1S_k(\GL_2(A))\oplus\delta_tS_k(\GL_2(A))$ one has $U_t\delta_t=0$ (in
characteristic $p$ the $q$ translates add up to zero), and
$U_t\delta_1(\varphi)=\delta_1(T_t\varphi)+c\cdot\delta_t(\varphi)$ for a power $c$ of $t$
\cite[Section~2.6.1]{BV22a}. In the basis $\delta_1(\varphi_i),\delta_t(\varphi_i)$ the matrix of
$U_t$ is block lower triangular with diagonal blocks $T_t$ and $0$, so its characteristic polynomial
on $S^{\old}$ is $X^{J_m}P_m(X)$. On $S^{\new}$, $U_t^2=t^k$ \cite[Section~2.6.2]{BV22a}; as $k$ is
odd, $X^2+t^k$ is irreducible over $\F_2(t)$, so the characteristic polynomial there is
$(X^2+t^k)^{J_{m-1}}$.

(iii) The roots of $X^2+t^k$ have valuation $k/2$; the nonzero roots of $P_m$ have valuation at most
$J_m<k/2$ by Theorem~C.
\end{proof}

\begin{remark}[Theorem~C is far from sharp]
The bound $J_m$ is about $k/3$, while the largest slope of $T_t$ found by computation in weight
$2^m+1$ is $(2^{m-1}+1)/2$, about $k/4$, for $m=2,\dots,5$ (\textsc{verified}). The bound suffices
here because the new slope $k/2$ is much larger than $J_m$.
\end{remark}

\begin{remark}[consequences for $U_t$, \textsc{proved}]
By (ii), the Newton polygon of $U_t$ has its last edge from $J_m$ to $J_{m+1}$, of slope $(n+1)/2$
and length $2J_{m-1}$; and by~\eqref{eq:elem} and Corollary~\ref{cor:A} ($B=M$) its vertices
include every Jacobsthal index $j\le J_{m+1}$, the vertex at $j$ having ordinate $j(j+1)/2$.
Between two consecutive vertices $J_r$ and $J_{r+1}$ there are $2J_{r-1}$ slopes, of mean
$(2^r+1)/2$.
\end{remark}

\begin{remark}[\textsc{verified}, $m=2,\dots,5$]
The identity (ii) has been checked directly on the characteristic polynomials over $\F_2[t]$. The
slopes of $U_t$ are $1$ ($\times1$), $5/2$ ($\times2$), $9/2$ ($\times2$), $17/2$ ($\times6$),
$33/2$ ($\times10$) for $m=5$, in agreement with \cite[Ex.~6.10]{BV22a}.
\end{remark}

\begin{remark}[\textsc{verified}, $m=2,\dots,5$; \textsc{open} in general]\label{rem:tower}
The slopes of $T_t$ in weight $2^m+1$ coincide with the slopes of $U_t$ in weight $2^{m-1}+1$. If
this holds for all $m$, the slopes of $U_t$ in weight $2^m+1$ are exactly $(2^r+1)/2$ with
multiplicity $2J_{r-1}$ ($r=2,\dots,m$), together with $1$ ($\times1$); this is the tower case of
\cite[Conj.~6.9]{BV22a}. It is \emph{not} proved here.
\end{remark}

\begin{remark}[why \cite{dV26} does not apply]\label{rem:dv}
With $q=2$ the hypothesis of \cite{dV26} asks that all Hecke eigenvalues in level one be simple. In
fact $P_m(X)=(X+t)\cdot Q_m(X^2)$ for some $Q_m\in\F_2[t][X]$ (\textsc{verified} for $m=2,\dots,5$),
and in characteristic $2$ every root of a polynomial in $X^2$ is multiple.
\end{remark}

\begin{remark}[neighbouring weights, \textsc{verified}]
For $q=2$ and any $n$, put $r=\rk(M+\Pi)=\dim S_{n+1}(\GL_2(A))$. If $\det(M+\Pi)[0{:}r]\ne0$ and
$2r<n+1$, the proof of the Main Theorem applies verbatim in weight $n+1$. For $n\le160$ both
conditions hold exactly when $n$ is of the form $2^e-1$, $2^e$ or $2^e+1$. Only the case $n=2^e$ is
proved here.
\end{remark}

\section{Verification}

The ancillary script \texttt{anc/verif\_all.py} (pure Python with numpy; no parameter to enter)
checks, and aborts its summary on the first failure:
\begin{itemize}
\item[{[1]}] $M=I+T+U$ against formula (11) of \cite{BV22a} ($m\le6$); identities~\eqref{eq:rel},
\eqref{eq:M3}, \eqref{eq:MVS}, the triangularity of $V$ and the diagonal of $S$ ($m\le9$);
\item[{[2]}] Lemma~\ref{lem:ker} and every step of the proof of Proposition~\ref{prop:dyadic}
($m\le8$);
\item[{[3]}] Theorem~\ref{thm:inj} ($m\le9$) and the restriction map of its proof (levels $\le8$);
\item[{[4]}] Corollary~\ref{cor:A} for $i\le512$;
\item[{[5]}] the combinatorial form of Theorem~A, by counting perfect matchings directly ($N\le16$);
\item[{[6]}] Lemmas~\ref{lem:pi}, \ref{lem:fg} and Theorem~\ref{thm:level1}, and $I+M\Pi=M+\Pi$
($m\le9$);
\item[{[7]}] the Main Theorem (ii)--(iii) and Theorem~C on exact characteristic polynomials over
$\F_2[t]$ ($m\le5$), with the observations of Remarks~\ref{rem:tower} and~\ref{rem:dv};
\item[{[8]}] the observation on neighbouring weights ($n\le160$).
\end{itemize}
All 52 checks pass.

\end{document}